\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\des}[2]{[\sigma_{#1}>\sigma_{#2}]}
\newcommand{\ald}[2]{[\alpha_{#1}>\alpha_{#2}]}
\begin{document}
\title{Homomesic combinations of patterns that end in an adjacent pair under Lehmer code rotation}
\hypersetup{pdftitle={Homomesic combinations of patterns that end in an adjacent pair under Lehmer code rotation},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 24 December 2026}
\maketitle
\begin{abstract}
Lehmer code rotation adds $1$ to every digit of the Lehmer code of a permutation, modulo the size of that digit. A statistic is homomesic if it has the same average on every orbit. Problem~4.36 of Elder, Lafreni\`ere, McNicholas, Striker, and Welch (Math.\ Comp.\ 93 (2024), 921--976) asks which permutation patterns are homomesic. We study patterns of length $k$ whose occurrences must have their last two letters in adjacent positions, and the space of homomesic linear combinations of the $k!$ corresponding counts on $S_n$.

We prove that this space has dimension at least $k$ for all $n\ge k\ge3$. The $k$ independent combinations are explicit: the constant, the comparison of the last two letters, and $k-2$ weighted numbers of descents of the pattern, with weights that depend on $n$. For $k=3$ and $n\ge6$ equality is known. Computer calculations with ranks modulo a prime give equality for $4\le k\le7$ and several values of $n$, and we conjecture it for all $k$ and all large $n$. The lower bound is formalized in Lean~4.
\end{abstract}

\section{Results}\label{sec:results}
Write a permutation $\sigma\in S_n$ of $\{0,\dots,n-1\}$ as $\sigma_0\dots\sigma_{n-1}$. Its Lehmer code is $(L_0,\dots,L_{n-1})$ with $L_p(\sigma)=|\{q>p:\sigma_q<\sigma_p\}|$, so $0\le L_p\le n-1-p$, and the digits can be chosen independently. Lehmer code rotation $T$ replaces every $L_p$ by $L_p+1\bmod(n-p)$. A statistic $f\colon S_n\to\mathbb{Q}$ is \emph{homomesic} if its average is the same on every orbit of $T$.

Let $k\ge3$. For $\alpha\in S_k$ let $[\alpha]^{*}(\sigma)$ be the number of $k$-tuples of positions
\[
 p_0<p_1<\dots<p_{k-2}<p_{k-1}\qquad\text{with}\qquad p_{k-1}=p_{k-2}+1
\]
on which the letters of $\sigma$ have the relative order $\alpha$. This is the count of a vincular pattern in which only the last two letters are required to be adjacent; for $k=3$ it is usually written $a$-$bc$. For $c\colon S_k\to\mathbb{Q}$ put $F_c=\sum_{\alpha\in S_k}c(\alpha)[\alpha]^{*}$, and let
\[
 H^{*}(k,n)=\{\,c:F_c\text{ is homomesic on }S_n\,\}.
\]

Problem~4.36 of~\cite{elder} asks for the homomesic patterns. No single vincular pattern of length at least~4 is homomesic~\cite{single}, so for longer patterns one has to look at combinations. For classical patterns, without an adjacency condition, the dimension of the space of homomesic combinations is $\sum_{r\ge0}\binom{k+1-r}{2r}$ for all large $n$~\cite{lower,upper}. With an adjacency condition only $k=3$ has been treated: $\dim H^{*}(3,n)=3$ for $n\ge6$~\cite[Section~6]{prior}. Here we give a lower bound for every $k$.

\begin{theorem}\label{thm:lower}
$\dim H^{*}(k,n)\ge k$ for all $n\ge k\ge3$.
\end{theorem}

The $k$ combinations are explicit. Let $[P]$ be $1$ if $P$ holds and $0$ otherwise, and $\binom uv=0$ for $0\le u<v$. For $0\le e\le k-3$ put $D=k-3-e$ and
\begin{equation}\label{eq:gamma}
 \gamma_e(\nu)=1-\sum_{\mu=0}^{D}(-1)^{D-\mu}\binom{\nu}{\mu}\binom{n-3-e-\mu}{D-\mu}^{-1},
\end{equation}
\begin{equation}\label{eq:ce}
 c_e(\alpha)=\sum_{e\le i<j\le k-2}\binom ie\,\gamma_e(j-1-e)\,\ald ij+\sum_{i=0}^{k-3}\binom ie\,\ald i{k-1}.
\end{equation}
The binomial coefficients in the denominators are not $0$ because $n\ge k$.

\begin{theorem}\label{thm:gen}
Let $n\ge k\ge3$. The constant $1$, the function $\kappa(\alpha)=\ald{k-2}{k-1}$, and $c_0,\dots,c_{k-3}$ are linearly independent elements of $H^{*}(k,n)$. For $0\le e\le k-3$ there are numbers $t_0,\dots,t_{n-2}$, depending on $n,k,e$, with
\begin{equation}\label{eq:main}
 F_{c_e}(\sigma)=\sum_{p=0}^{n-2}\Bigl(\binom pe\binom{n-3-e}{k-3-e}L_p(\sigma)+t_p\,\des p{p+1}\Bigr)\qquad(\sigma\in S_n).
\end{equation}
\end{theorem}

\paragraph{Examples.} For $k=3$ the three functions are $1$, $\ald12$, and $c_0=\ald02$. For $k=4$ they are $1$, $\ald23$, $c_1=\ald13$, and, after multiplication by $n-3$,
\begin{equation}\label{eq:ex}
 (n-3)c_0=(n-2)\ald01+\ald02+\ald12+(n-3)\bigl(\ald03+\ald13\bigr).
\end{equation}
In general $c_{k-3}=\ald{k-3}{k-1}$, because $D=0$ gives $\gamma=0$. The other $c_e$ depend on $n$.

\section{Proof}\label{sec:proof}
\begin{lemma}\label{lem:digits}
For $0\le p\le n-2$ the statistics $L_p$ and $\des p{p+1}$ are homomesic.
\end{lemma}
\begin{proof}
On an orbit $L_p$ runs through $0,\dots,n-p-1$ cyclically, so its average is $(n-p-1)/2$. We have $\sigma_p>\sigma_{p+1}$ if and only if $L_p>L_{p+1}$. The moduli $n-p$ and $n-p-1$ of these digits are coprime, so the pair $(L_p,L_{p+1})$ takes all its values equally often on every orbit. These facts are in~\cite[Lemmas~4.9 and~4.10]{elder}.
\end{proof}

An occurrence of a pattern is determined by the set $S=\{p_0,\dots,p_{k-2}\}$, which can be any $(k-1)$-subset of $\{0,\dots,n-2\}$. For $p\in S$ let $\rho_S(p)$ be the number of elements of $S$ below $p$, so that $\rho_S(p_i)=i$.

\begin{lemma}\label{lem:count}
Let $e,\mu\ge0$ with $e+\mu\le k-3$, and $0\le p<r\le M-1$, where $M\ge k-1$. The sum over the $(k-1)$-subsets $S$ of $\{0,\dots,M-1\}$ that contain $p$ and $r$ is
\[
 \sum_{S}\binom{\rho_S(p)}{e}\binom{\rho_S(r)-1-e}{\mu}=\binom pe\binom{r-1-e}{\mu}\binom{M-2-e-\mu}{k-3-e-\mu}.
\]
\end{lemma}
\begin{proof}
Only sets with $\rho_S(p)\ge e$ contribute, and for these $\rho_S(r)-1-e\ge0$. The left side counts triples $(S,Z,Y)$, where $Z$ is a set of $e$ elements of $S$ below $p$ and $Y$ is a set of $\mu$ elements of $S$ below $r$ that avoids $Z\cup\{p\}$. Choose $Z$ in $\binom pe$ ways, then $Y$ in $\binom{r-1-e}\mu$ ways, and then the remaining $k-3-e-\mu$ elements of $S$ among $M-2-e-\mu$ positions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gen}]
\emph{Homomesy.} $F_1$ is the constant $\binom{n-1}{k-1}$, and $F_\kappa=\sum_q\binom q{k-2}\des q{q+1}$ is homomesic by Lemma~\ref{lem:digits}. If~\eqref{eq:main} holds, then $F_{c_e}$ is homomesic by the same lemma. To prove~\eqref{eq:main}, write
\[
 F_{c_e}(\sigma)=\sum_{0\le p<r\le n-1}w(p,r)\,\des pr .
\]
Each term $\ald ij$ of $c_e$ compares the letters at the positions $p_i$ and $p_j$ of an occurrence. For $j\le k-2$ both positions are in $S$. The last sum of~\eqref{eq:ce} compares $p_i$ with $p_{k-1}=\max S+1$. So $w(p,r)=A(p,r)+B(p,r-1)$, where
\[
 A(p,r)=\sum_{S\ni p,r}\binom{\rho_S(p)}e\gamma_e(\rho_S(r)-1-e),\qquad
 B(p,q)=\sum_{\substack{S\ni p\\ \max S=q}}\binom{\rho_S(p)}e ,
\]
with $A(p,n-1)=0$ and $B(p,q)=0$ for $q\le p$. Let $R=n-3-e$. Lemma~\ref{lem:count} with $M=n-1$ and~\eqref{eq:gamma} give, for $p<r\le n-2$,
\[
 A(p,r)=\binom pe\Bigl(\binom RD-\sum_{\mu=0}^D(-1)^{D-\mu}\binom{r-1-e}\mu\Bigr).
\]
Let $r\ge p+2$. If $p<e$ then $A(p,r)=0$. If $p\ge e$, the identity $\sum_{\mu=0}^D(-1)^{D-\mu}\binom{x+1}\mu=\binom xD$ for $x\ge0$ gives $A(p,r)=\binom pe\bigl(\binom RD-\binom{r-2-e}D\bigr)$. Lemma~\ref{lem:count} with $\mu=0$ and $M=q+1$ gives $B(p,q)=\binom pe\binom{q-1-e}D$ for $q>p$ and $q\ge k-2$. For $p<q<k-2$ there is no such $S$, and the formula still holds, because either $p<e$ or $0\le q-1-e<D$. So for $p+2\le r\le n-2$
\[
 w(p,r)=\binom pe\Bigl(\binom RD-\binom{r-2-e}D\Bigr)+\binom pe\binom{r-2-e}D=\binom pe\binom RD .
\]
For $r=n-1$ the term $A$ is absent, and $B(p,n-2)=\binom pe\binom{n-3-e}D$ is the same number. Hence $w(p,r)=\binom pe\binom RD$ whenever $r\ge p+2$. As $\sum_{r>p}\des pr=L_p$, this is~\eqref{eq:main} with $t_p=w(p,p+1)-\binom pe\binom RD$.

\emph{Independence.} For $0\le i\le k-1$ let $\alpha^{(i)}\in S_k$ be the permutation whose last letter is $i$ and whose first $k-1$ letters are increasing. Then $\alpha^{(i)}_a>\alpha^{(i)}_{k-1}$ if and only if $a\ge i$, for $0\le a\le k-2$, and there are no other descents. So
\[
 \kappa(\alpha^{(i)})=[\,i\le k-2\,],\qquad c_e(\alpha^{(i)})=\sum_{a=i}^{k-3}\binom ae .
\]
Suppose $\lambda+\lambda'\kappa+\sum_eg_ec_e=0$. The values at $\alpha^{(k-1)}$ and $\alpha^{(k-2)}$ give $\lambda=0$ and $\lambda'=0$. The difference of the values at $\alpha^{(i)}$ and $\alpha^{(i+1)}$ for $0\le i\le k-3$ gives $\sum_{e=0}^{k-3}g_e\binom ie=0$. This system is triangular with diagonal entries $\binom ii=1$, so all $g_e$ are $0$.
\end{proof}
Theorem~\ref{thm:lower} follows.

\paragraph{Check of an example.} For~\eqref{eq:ex} and $p+2\le r\le n-2$ the third element $s$ of $S$ lies below $p$, between $p$ and $r$, or above $r$. These cases contribute $p$, $r-p-1$, and $(n-2)(n-2-r)$ to $w(p,r)$. The occurrences with last position $r$ contribute $(n-3)(r-2)$. The sum is $(n-3)^2$, independent of $r$ and $p$.

\section{Upper bounds for small length}\label{sec:comp}
For $k=3$ and $n\ge6$ the bound is an equality~\cite[Section~6]{prior}. We computed upper bounds for $\dim H^{*}(k,n)$ in two ways.

First, by orbit sums. If $c\in H^{*}(k,n)$, then $c$ is orthogonal to the difference of the vectors of orbit sums $(\sum_{\sigma\in O}[\alpha]^{*}(\sigma))_\alpha$ of any two orbits, because all orbits have the same number of elements~\cite[Theorem~4.8]{elder}. So $\dim H^{*}(k,n)\le k!-R$, where $R$ is the rank of any set of such differences.

Second, by Fourier coefficients. The digits identify $S_n$ with the group $\prod_p\mathbb{Z}/(n-p)$, and $T$ is the translation by $(1,\dots,1)$. A function is homomesic if and only if its Fourier coefficients vanish at all nontrivial characters that are trivial on $(1,\dots,1)$. Each such character gives a linear equation for $c$, and any set of these equations gives an upper bound.

Table~\ref{tab} lists the pairs $(k,n)$ with $k\ge4$ for which the bound obtained is $k$. All ranks were computed modulo a prime $p$. The orbit sums are integers. The Fourier equations, multiplied by $n!$, have coefficients in $\mathbb{Z}[\zeta]$, where $\zeta$ is a root of unity whose order $D$ is a common multiple of the orders of the characters used. We take $p\equiv1\pmod D$ and replace $\zeta$ by an element of order $D$ in $\mathbb{F}_p$. This is a ring homomorphism $\mathbb{Z}[\zeta]\to\mathbb{F}_p$, so a minor that is nonzero modulo $p$ is nonzero. In both cases the computed rank is at most the rank in characteristic~$0$, so the upper bounds are rigorous if the programs are correct. With Theorem~\ref{thm:lower} they give $\dim H^{*}(k,n)=k$ for these pairs. For $k=6$ and $n=12,13,14$ the orbit sums also give the bound $6$. For $k=4$, $n=7$ the Fourier equations gave only the bound $13$. Theorem~\ref{thm:lower} does not depend on any computation.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rll@{}}
\toprule
$k$ & $n$ & method\\
\midrule
4 & 8, 9, 10, 11, 12 & Fourier coefficients\\
5 & 9, 10, 11, 12, 13, 14, 15, 18 & Fourier coefficients\\
6 & 11, 12, 13, 14, 15, 18 & Fourier coefficients\\
7 & 14 & orbit sums\\
\bottomrule
\end{tabular}
\caption{Pairs with computed upper bound $\dim H^{*}(k,n)\le k$.}\label{tab}
\end{table}

We conjecture that $\dim H^{*}(k,n)=k$ for every $k\ge3$ and all sufficiently large $n$. For classical patterns the corresponding dimension does not increase with $n$ once $n\ge2k-1$~\cite[Theorem~6]{combos}, so one value of $n$ settles all larger ones. The proof averages over the first digit. With an adjacency condition this does not work in the same way: the averaged letter can end up to the right of the adjacent pair, and the result is no longer a combination of patterns of the same kind.

The programs \path{smallchar.py}, \path{smallchar2.py} (Fourier coefficients) and \path{dims.py}, \path{mk_orb.c} (orbit sums) are in the directory \path{scripts/lehmer-adjacent} of the repository named in Section~\ref{sec:formal}, with the parameters of the runs.

\section{Formalization}\label{sec:formal}
Theorem~\ref{thm:lower} is formalized in Lean~4~\cite{lean} (\texttt{v4.36.0}) with Mathlib~\cite{mathlib} (tag \texttt{v4.36.0}), in \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{dddac1bd0e3b38d61472cdc6cceba417eac8ccdd}):
\begin{verbatim}
theorem le_finrank_homSpaceV {k n : Nat}
    (hk : 3 <= k) (hn : k <= n) :
    k <= Module.finrank Q (homSpaceV (lastAdj k) n)
\end{verbatim}
(symbols transcribed to ASCII; \texttt{Q} stands for the rational numbers). Here \texttt{homSpaceV adj n} is the space of rational vectors $c$, indexed by $S_k$, for which the combination of the vincular pattern counts with adjacency conditions \texttt{adj} has the same average on all orbits of $T$ on $S_n$, and \texttt{lastAdj k} requires exactly the last two letters to be adjacent.
\begin{itemize}\raggedright
\item \path{Proofs/LehmerAdj_Count.lean}: Lemma~\ref{lem:count} (\texttt{count\_two}) and the summation in the proof of Theorem~\ref{thm:gen} (\texttt{sum\_pairSum}).
\item \path{Proofs/LehmerAdj_Low.lean}: the functions $c_e$ (\texttt{cE}), homomesy (\texttt{cE\_mem}), independence (\texttt{gen\_indep}), and the theorem.
\item \path{Proofs/Check/LehmerAdj.lean}: the axiom check.
\end{itemize}
\texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The computations of Section~\ref{sec:comp} are not formalized.

A search on 24 December 2026 (arXiv, Zenodo, GitHub repositories and issues, and the web) found no earlier work on homomesic combinations of vincular patterns of general length.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}